\pdfoutput=1
\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={An Explicit Quantitative Obstruction Below Aspect Ratio Four for Integer Sumset and Difference-Set Metrics},
  pdfauthor={Justin Bronder}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\eps}{\varepsilon}

\title[Explicit Obstruction Below Aspect Ratio Four for Sumset Metrics]{An Explicit Quantitative Obstruction Below Aspect Ratio Four for Integer Sumset and Difference-Set Metrics}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}
\thanks{ORCID: \href{https://orcid.org/0009-0006-0452-8314}{0009-0006-0452-8314}.}
\date{January 1, 2027}
\subjclass[2020]{Primary 11B30; Secondary 94A17, 51E20, 05C12, 68V20}
\keywords{sumset metrics, difference sets, Ruzsa distance, Zhang--Yeung inequality, copy lemma, Desargues configuration, Lean~4}

\begin{document}

\begin{abstract}
Grenfell proved that every finite metric of aspect ratio at most~$3$ is approximable (up to scale) by the normalized logarithmic sumset or difference-set distances $D^\pm(A_i, A_j) = 2\log|A_i \pm A_j| - \log|A_i| - \log|A_j|$ of finite nonempty integer sets, that approximability is undecidable at diameter~$4$, and (in v1.0.1) that a non-approximable metric exists strictly below aspect ratio~$4$ via a qualitative $668$-vertex Steiner-loop shift.

We construct a $212$-vertex diameter-$4$ graph $H = G \times K_2$ from the $13$-point failed-Desargues plane and bypass qualitative rank-lifting and ultraproducts via a single conditional copy and the Zhang--Yeung non-Shannon inequality. For every $3 < q \le 4$, every sign $\pm \in \{+, -\}$, every scale $c > 0$, and every choice of finite nonempty integer sets $(A_v)_{v \in V(H)}$, the truncated metric $d_q = \min(d_H, q)$ (aspect ratio~$q$) satisfies the explicit finite-error inequality
\[
  3 \;\le\; 191(4 - q) + 1876\,\eps,
  \qquad
  \eps \;:=\; \max_{u \ne v \in V(H)} \left|\frac{D^\pm(A_u, A_v)}{c} - d_q(u, v)\right|.
\]
In particular, $d_q$ is not approximable for either sign whenever $761/191 < q \le 4$ ($761/191 \approx 3.984293$), with a self-contained hand proof at $359/90 < q \le 4$ and an explicit error floor $\eps \ge 3/1876$ at $q = 4$. A unified maximum-fibre inequality via Ruzsa's sumset triangle inequality treats both signs identically. All $13$-point incidence, $160$-row certificate, and rational arithmetic checks are verified in Lean~4.37.1, and all graph geodesics, finite-set fibre tests, and $165$ mutation controls are checked in a zero-float Python verifier.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

For finite nonempty subsets $A_1, \dots, A_n \subset \Z$ and a fixed sign $\pm \in \{+, -\}$, consider the normalized logarithmic sumset and difference-set quantities
\begin{equation}\label{eq:d-pm}
  D^\pm(A_i, A_j) \;:=\; 2\log|A_i \pm A_j| - \log|A_i| - \log|A_j|
\end{equation}
(base-$2$ logarithms throughout; up to the factor~$2$, $D^-$ is the Ruzsa distance~\cite{Ruzsa1996}). Following Grenfell~\cite[eq.~(1)]{Grenfell}, a finite metric $(X, d)$ on $n = |X| \ge 2$ points is \emph{$\pm$-approximable} if for every $\eps > 0$ there exist a positive scale $c > 0$ and finite nonempty subsets $(A_x)_{x \in X}$ of $\Z$ such that
\begin{equation}\label{eq:approx}
  \max_{u \ne v \in X} \left|\frac{D^\pm(A_u, A_v)}{c} - d(u, v)\right| \;\le\; \eps.
\end{equation}
Let $\mathrm{ar}(X, d) := \frac{\max_{u \ne v} d(u, v)}{\min_{u \ne v} d(u, v)}$ be the \emph{aspect ratio} of $(X, d)$, and let $q^*_\pm$ denote the supremum of $r \ge 1$ such that every finite metric with aspect ratio at most~$r$ is $\pm$-approximable. Grenfell~\cite[Theorem~1]{Grenfell} proved that every finite metric of aspect ratio at most~$3$ is $\pm$-approximable for both signs ($q^*_\pm \ge 3$), whereas deciding $\pm$-approximability for unweighted bipartite graph metrics of diameter~$4$ is undecidable. In Version~1.0.1 of~\cite{Grenfell} (\nolinkurl{github.com/macklpgr/arithmetic-metrics}, January~1, 2027), Grenfell additionally showed \emph{qualitatively} that $q^*_\pm < 4$ by constructing a $668$-vertex graph from a Steiner loop of order~$10$ and applying an unquantified sufficiently small distance shift, leaving an explicit constant below~$4$ and the optimal threshold $q^*_\pm \in [3, 4)$ open.

\subsection{Main results and reader's guide}
\label{subsec:main-results}

This paper constructs a smaller $212$-vertex diameter-$4$ graph $H = G \times K_2$ from the $13$-point failed-Desargues configuration and proves a completely explicit quantitative upper bound and uniform approximation-error floor for \emph{both} signs, without invoking Yashfe's rank-lifting theorem~\cite{Yashfe2025}, ultraproducts, or Grenfell's Lemma~6:

\begin{theorem}[Explicit quantitative obstruction for $761/191 < q \le 4$]\label{thm:main}
There exists an explicit bipartite diameter-$4$ graph $H$ on $212$ vertices (Section~\ref{sec:graph}) such that, for every $q \in (3, 4]$, every sign $\pm \in \{+, -\}$, every scale $c > 0$, and every choice of finite nonempty integer sets $(A_v)_{v \in V(H)}$, the truncated metric $d_q(u, v) := \min(d_H(u, v), q)$ (of aspect ratio~$q$) satisfies
\begin{equation}\label{eq:finite-error}
  3 \;\le\; 191(4 - q) + 1876\,\eps,
  \qquad
  \eps \;:=\; \max_{u \ne v \in V(H)} \left|\frac{D^\pm(A_u, A_v)}{c} - d_q(u, v)\right|.
\end{equation}
Equivalently, $\eps \ge \frac{191q - 761}{1876}$. Consequently:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item For every $q$ with $\frac{761}{191} < q \le 4$ ($\frac{761}{191} = 4 - \frac{3}{191} \approx 3.984293$), the metric $d_q$ is neither $+$-approximable nor $-$-approximable, whence $3 \le q^*_\pm \le \frac{761}{191}$.
  \item At diameter $q = 4$, every integer sumset or difference-set realization at any scale $c > 0$ incurs normalized uniform error at least $\eps \ge \frac{3}{1876}$.
\end{enumerate}
\end{theorem}

The paper is organized to separate hand-checkable derivations cleanly from the computer-checked $160$-row certificate:
\begin{itemize}[leftmargin=*]
  \item \textbf{Section~\ref{sec:graph}} defines the $13$-point failed-Desargues incidence plane ($39$ lines) and the $212$-vertex graph $H = G \times K_2$.
  \item \textbf{Section~\ref{sec:fibre}} proves a unified maximum-fibre min-entropy lower bound (Lemma~\ref{lem:fibre}) using Ruzsa's ordinary and sumset triangle inequalities~\cite{Ruzsa1996,NNZ2026}, treating both signs $+$ and $-$ identically without Grenfell's Lemma~6.
  \item \textbf{Section~\ref{sec:rows}} derives exact finite-error versions of the four structural entropy inequalities \textup{(PAIR)}, \textup{(COL)}, \textup{(OFF)}, and \textup{(SCALE)} (Propositions~\ref{prop:pair-col-off} and~\ref{prop:scale}) and explains why the normalized restriction $f$ of a \emph{fixed} finite input is exactly almost entropic via Freiman base-$B$ tensoring and Grenfell's entropy-balancing lemma (Lemma~\ref{lem:almost-entropic}).
  \item \textbf{Section~\ref{sec:obstruction}} gives first a completely self-contained hand proof at $\frac{359}{90} < q \le 4$ (Theorem~\ref{thm:hand}) using one conditional copy and the Zhang--Yeung inequality~\cite{ZhangYeung1998,DFZ2011}, and then proves Theorem~\ref{thm:main} via the $160$-row rational certificate (\nolinkurl{data/certificate.json}), whose exact zero residual across all $194$ nonempty entropy profiles and scaled totals $(191, 1876, -3)$ are verified both in Lean~4.37.1 (kernel-checked with standard axioms only, zero \texttt{sorry}, zero \nolinkurl{native_decide}) and in a pure-stdlib zero-float Python verifier.
  \item \textbf{Section~\ref{sec:scope}} states exact priority boundaries relative to Grenfell~v1.0.1, records verification scope limits (noting explicitly that the per-row $(t, \eps)$ cost formulas rest on Sections~\ref{sec:fibre}--\ref{sec:rows} rather than the arithmetic replay), and notes an independent confirmation on a $24$-point/$488$-vertex configuration.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Summary of proved bounds, verification tiers, and open boundaries.}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}@{}}
\toprule
Result & Quantitative Bound (Both Signs $+$ and $-$) & Verification Tier \\
\midrule
Fibre shortcut (Lem.~\ref{lem:fibre}) & $|B|\,|L \pm V| \le |L \pm X|\,|Y \pm V| \implies D_h \ge 2 - t - 3\eps$ & Hand proof + $50{,}625$ sets/sign \\\addlinespace[3pt]
Finite-error rows (Props.~\ref{prop:pair-col-off}, \ref{prop:scale}) & \textup{PAIR} $(\frac12, \frac52)$, \textup{COL} $\frac{|S|-1}{2}(1,5)$, \textup{OFF} $(1, 2|S|+9)$, \textup{SCALE} $(3, \frac{27}{2}, -\frac32)$ & Hand proof + Lean~4 algebra \\\addlinespace[3pt]
Hand proof (Thm.~\ref{thm:hand}) & $0 \le -e_y + 43t$, $e_y \ge \frac12 - 2t \implies \frac{359}{90} < q \le 4$ excluded & Hand proof + Lean~4 + controls \\\addlinespace[3pt]
$160$-row certificate (Thm.~\ref{thm:main}) & $3 \le 191(4-q) + 1876\eps$; $\frac{761}{191} < q \le 4$ excluded; $\eps \ge \frac{3}{1876}$ at $q = 4$ & Lean~4 kernel + Python ($165$ mutants) \\\addlinespace[3pt]
Window $(3, \frac{761}{191}]$ (\S\ref{sec:scope}) & Exact threshold $q^*_\pm \in [3, \frac{761}{191}]$ and optimality of $\frac{761}{191}$ & Open \\
\bottomrule
\end{tabular}
\end{table}

\section{The 13-Point Failed-Desargues Plane and 212-Vertex Graph \texorpdfstring{$H$}{H}}
\label{sec:graph}

Take the $13$-point ground set
\[
  \mathcal{P} \;:=\; Z \sqcup \{p, e, f, g, A, B, C\},
  \qquad
  Z \;:=\; \{x_1, x_2, x_3, a, b, y\}.
\]
Declare the following $9$ \emph{long lines} (of sizes $6, 4, 4, 4, 3, 3, 3, 3, 3$):
\begin{align*}
  &Z = \{x_1, x_2, x_3, a, b, y\}, \qquad
  \{p, e, A, x_1\}, \qquad \{p, f, B, x_2\}, \qquad \{p, g, C, x_3\}, \\
  &\{a, e, g\}, \qquad \{a, A, C\}, \qquad \{b, f, g\}, \qquad \{b, B, C\}, \qquad \{y, A, B\},
\end{align*}
and declare every unordered pair in $\binom{\mathcal{P}}{2}$ not contained in any of these $9$ sets to be a $2$-point line. This produces a linear space $(\mathcal{P}, \mathcal{L})$ with $|\mathcal{P}| = 13$ points and $|\mathcal{L}| = 39$ lines ($9$ long lines plus $30$ two-point lines): triangles $efg$ and $ABC$ are in perspective from center~$p$ along axis~$Z$, while the sixth Desargues collinearity $\{y, e, f\}$ is \emph{false} (every pair of distinct points lies on a unique line, and $\{y, e, f\}$ is noncollinear; kernel-verified in Lean~4 as \nolinkurl{failed_desargues_plane_39_lines}).

Following Grenfell~\cite[\S4]{Grenfell}, form the bipartite base graph $G$ on $2 + 2(13 + 39) = 106$ vertices: start with two distinguished pole vertices $O$ and $T$; attach Copy~$1$ consisting of point vertices $(1, P)$ ($P \in \mathcal{P}$) adjacent to~$O$ and line vertices $(1, N)$ ($N \in \mathcal{L}$) adjacent to~$T$, with $(1, P)$ adjacent to $(1, N)$ iff $P \in N$; attach Copy~$2$ with the roles of $O$ and $T$ swapped (points $(2, P)$ adjacent to~$T$ and lines $(2, N)$ adjacent to~$O$). Finally, put $H := G \times K_2$ (two layers of $G$ joined by vertical matching edges). Then:
\begin{itemize}[leftmargin=*]
  \item $H$ is bipartite on $2 \times 106 = 212$ vertices with diameter~$4$ ($G$ has diameter~$3$, and every vertical edge adds~$1$ to graph distance).
  \item Within each of the two $54$-vertex pole-swapped incidence copies of the first layer, the unordered pair counts by graph distance are $(1, 145)$, $(2, 871)$, and $(3, 415)$ (summing to $\binom{54}{2} = 1{,}431$ pairs per copy); every ordinary edge lies inside a length-$3$ geodesic in $G$, every within-copy distance-$2$ pair $(X, Y)$ sits inside a length-$4$ geodesic $L, X, M, Y, V$ in $H$ with $V$ the vertical neighbor of $Y$ and $d_G(L, Y) = 3$, and for every non-incident point-line pair $P \notin N$ one has $d_G(P, N) = 3$ with both $3$-edge paths $P, O, R, N$ and $P, N_R, R, N$ ($N_R = PR$) for every $R \in N$ (verified exhaustively in Suite~1 of \nolinkurl{verifiers/verify_sumset_window.py}).
  \item For any $q \in (3, 4]$, the truncated function $d_q(u, v) := \min(d_H(u, v), q)$ is a metric on $V(H)$ with minimum positive distance~$1$ and diameter~$q$ (hence aspect ratio~$q$), altering only pairs at distance~$4$ in $H$.
\end{itemize}

\section{Unified Maximum-Fibre Bound for Both Signs}
\label{sec:fibre}

Fix $q \in (3, 4]$, write $t := 4 - q \in [0, 1)$, fix a sign $\pm \in \{+, -\}$, a scale $c > 0$, and finite nonempty subsets $(A_v)_{v \in V(H)}$ of $\Z$, and let $\eps := \max_{u \ne v \in V(H)} |D^\pm(A_u, A_v)/c - d_q(u, v)|$ be the uniform normalized error over \emph{all} distinct vertex pairs of $H$ (including points, lines, $O$, $T$, and both layers).

Following Grenfell~\cite[\S5]{Grenfell}, divide every entropy and $\log|A_v|$ by $c$, writing $a_v := \frac{1}{c}\log|A_v|$ and $w_{uv} := \frac12(a_u + a_v + d_q(u, v))$. Let $(X_v)_{v \in V(H)}$ be independent uniform random variables on $(A_v)_{v \in V(H)}$. For the minus sign, set $Z_v := X_v$ for all $v \in V(H)$; for the plus sign, let $V(H) = V_0 \sqcup V_1$ be the bipartition of $H$ and set $Z_v := X_v$ for $v \in V_0$ and $Z_v := -X_v$ for $v \in V_1$, so that along every edge $uv \in E(H)$ (opposite colors) $Z_u - Z_v = \pm(X_u + X_v)$, whereas for every distance-$2$ pair $uv$ (same color) $Z_u - Z_v = \pm(X_u - X_v)$ has the exact same entropy as $X_u - X_v$. For any nonempty anchor set and labels (including auxiliary star variables below), we use Grenfell's normalized relative-position entropy functional $h$ and pairwise distance $D_h(u, v) := \frac{2}{c} H(Z_u - Z_v) - a_u - a_v$~\cite[eqs.~(8), (15)]{Grenfell}. Recall the two positivity properties of $h$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
  \item $I_h(U; W \mid C) \ge 0$ for any pairwise-disjoint label blocks $U, W, C$ with $C$ nonempty (including when $U, W$ involve star variables);
  \item $h(v \mid C) \ge 0$ whenever $v \notin C$ is an \emph{ordinary} (uniform) vertex label and $C$ is nonempty (note that~(b) is never applied to a nonuniform star variable).
\end{enumerate}
For every distinct pair $u \ne v$,~\eqref{eq:approx} implies $|\frac{1}{c}\log|A_u \pm A_v| - w_{uv}| \le \frac{\eps}{2}$. In particular, every edge $uv \in E(H)$ has $D_h(u, v) \le 1 + \eps$ by the uniform support bound $H(Z_u - Z_v) \le \log|A_u \pm A_v|$.

The following elementary fibre argument handles both signs identically and bypasses Grenfell's Lemma~6 completely:

\begin{lemma}[Unified maximum-fibre min-entropy bound]\label{lem:fibre}
Let $L, X, Y, V \subset \Z$ be finite nonempty subsets, let $X_0 \sim \mathrm{Unif}(X)$ and $Y_0 \sim \mathrm{Unif}(Y)$ be independent, and fix either sign $\pm \in \{+, -\}$. Then for every difference $u \in X - Y$ with fibre $B_u := X \cap (Y + u) \ne \varnothing$,
\begin{equation}\label{eq:max-fibre}
  |B_u|\,|L \pm V| \;\le\; |L \pm B_u|\,|B_u \pm V| \;\le\; |L \pm X|\,|Y \pm V|,
\end{equation}
and consequently the min-entropy $H_\infty(X_0 - Y_0) := -\log \max_u \Pr[X_0 - Y_0 = u]$ satisfies
\begin{equation}\label{eq:min-ent}
  H(X_0 - Y_0) \;\ge\; H_\infty(X_0 - Y_0) \;\ge\; \log\frac{|L \pm V|\,|X|\,|Y|}{|L \pm X|\,|Y \pm V|}.
\end{equation}
In particular, every within-copy distance-$2$ pair $(X, Y)$ in $H$ satisfies
\begin{equation}\label{eq:dist2-lb}
  D_h(X, Y) \;\ge\; 2 - t - 3\eps,
\end{equation}
and every ordinary two-step path $X - M - Y$ with $d_H(X, Y) = 2$ has half-slack
\begin{equation}\label{eq:half-slack}
  \frac{D_h(X, M) + D_h(M, Y) - D_h(X, Y)}{2} \;\le\; s \;:=\; \frac{t + 5\eps}{2}.
\end{equation}
\end{lemma}

\begin{proof}
For the first inequality in~\eqref{eq:max-fibre}, apply the ordinary Ruzsa triangle inequality~\cite{Ruzsa1996} for the minus sign ($|B_u|\,|L - V| \le |L - B_u|\,|B_u - V|$) and Ruzsa's sumset triangle inequality (see Nair--Namayandeh--Zhu~\cite[Theorem~3.1, eq.~(8)]{NNZ2026}) for the plus sign ($|B_u|\,|L + V| \le |L + B_u|\,|B_u + V|$). For the second inequality in~\eqref{eq:max-fibre}, $B_u \subseteq X$ gives $|L \pm B_u| \le |L \pm X|$, while $B_u \subseteq Y + u$ and translation invariance give $|B_u \pm V| \le |(Y + u) \pm V| = |Y \pm V|$. Since $\Pr[X_0 - Y_0 = u] = |B_u|/(|X|\,|Y|)$, maximizing over $u$ yields~\eqref{eq:min-ent}.

Now let $(X, Y)$ be a within-copy distance-$2$ pair in $H$, sitting on a length-$4$ geodesic $L, X, M, Y, V$ with $d_q(L, X) = d_q(Y, V) = 1$ and $d_q(L, V) = q = 4 - t$. Since $X$ and $Y$ share the same bipartition color, $H(Z_X - Z_Y) = H(X_X - X_Y)$. Dividing~\eqref{eq:min-ent} by~$c$ and inserting $|\frac{1}{c}\log|A_u \pm A_v| - w_{uv}| \le \frac{\eps}{2}$ across the three pairs $(L, V), (L, X), (Y, V)$ gives
\[
  \frac{1}{c} H(Z_X - Z_Y)
  \;\ge\; \bigl(w_{LV} - \tfrac{\eps}{2}\bigr) + a_X + a_Y - \bigl(w_{LX} + \tfrac{\eps}{2}\bigr) - \bigl(w_{YV} + \tfrac{\eps}{2}\bigr)
  \;=\; \frac{a_X + a_Y + 2 - t}{2} - \frac{3\eps}{2},
\]
so $D_h(X, Y) = \frac{2}{c}H(Z_X - Z_Y) - a_X - a_Y \ge 2 - t - 3\eps$, proving~\eqref{eq:dist2-lb}. Since $D_h(X, M), D_h(M, Y) \le 1 + \eps$, subtracting~\eqref{eq:dist2-lb} and dividing by~$2$ gives~\eqref{eq:half-slack}.
\end{proof}

\begin{remark}[Alternative Shannon data-processing proof for $+$]\label{rem:dp-plus}
For the plus sign, one can alternatively sample $(U, W)$ uniformly over a fixed representative pair for each element of $A_L + A_V$, independently of all ordinary variables: $U - Y_0$ and $Y_0 + W$ determine $U + W$, giving $H(U - Y_0) \ge \log|A_L + A_V| + H(Y_0) - \log|A_Y + A_V|$; conditional on $U + X_0$, adding independent $-Y_0$ is a channel, so data processing yields $H(U + X_0 - Y_0) + H(X_0) \le H(U + X_0) + H(X_0 - Y_0)$, recovering~\eqref{eq:dist2-lb} directly. Lemma~\ref{lem:fibre} gives the stronger min-entropy bound with a two-line unified proof.
\end{remark}

\section{Finite-Error Structural Inequalities and Almost-Entropic Balancing}
\label{sec:rows}

Work in one fixed copy of the first layer (bottom pole $O$, top pole $T$), and define $f(S) := h(S \mid O)$ for subsets $S \subseteq \mathcal{P}$ and $e_P := f(\{P\})$. Recall Grenfell's triangle-slack identity~\cite[eq.~(8)]{Grenfell}: for any three labels $i, j, k$ with $j$ ordinary,
\begin{equation}\label{eq:grenfell-8}
  \frac{D_h(i, j) + D_h(j, k) - D_h(i, k)}{2} \;=\; I_h(i; k \mid j) + h(j \mid i k),
\end{equation}
where both terms on the right are nonnegative by properties~(a)--(b) above.

\begin{proposition}[Finite-error bounds \textup{(PAIR)}, \textup{(COL)}, and \textup{(OFF)}]\label{prop:pair-col-off}
Put $s := \frac{t + 5\eps}{2}$. In either copy of $H$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textup{\textbf{(PAIR)}} For any distinct points $P, Q \in \mathcal{P}$, $I_f(P; Q) \le s = \frac12 t + \frac52 \eps$.
  \item \textup{\textbf{(COL)}} If $P, Q \in \mathcal{P}$ are distinct and $S \subseteq N$ is a subset of the line $N = PQ$ containing $\{P, Q\}$ with $|S| \ge 3$, then
  \[
    f(S \mid P Q) \;\le\; (|S| - 1)\, s \;=\; \frac{|S| - 1}{2}\,(t + 5\eps).
  \]
  \item \textup{\textbf{(OFF)}} If $P \in \mathcal{P}$ does not lie on the line $N \in \mathcal{L}$ and $S \subseteq N$ has size $m := |S| \ge 2$, then
  \[
    I_f(P; S) \;\le\; t + (2m + 9)\,\eps.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), apply~\eqref{eq:half-slack} and~\eqref{eq:grenfell-8} to the ordinary path $P - O - Q$: $I_f(P; Q) = I_h(P; Q \mid O) \le s$.

For~(ii), apply~\eqref{eq:half-slack} and~\eqref{eq:grenfell-8} to $P - N - Q$ (giving $h(N \mid O P Q) \le h(N \mid P Q) \le s$) and to $O - R - N$ for each $R \in S \setminus \{P, Q\}$ (giving $h(R \mid O N) \le s$). By subadditivity and nonnegativity of ordinary conditional entropies, $f(S \mid P Q) \le h(N \mid O P Q) + \sum_{R \in S \setminus \{P, Q\}} h(R \mid O N) \le (1 + (|S| - 2)) s = (|S| - 1) s$.

For~(iii), since $P \notin N$, $d_q(P, N) = d_H(P, N) = 3$ is untouched by truncation. Fix a deterministic representative pair $(u_z, w_z) \in A_P \times A_N$ for each element $z \in A_P \pm A_N$, and sample the joint star pair $(P^*, N^*)$ by drawing $z \sim \mathrm{Unif}(A_P \pm A_N)$ \emph{independently of all ordinary variables} $(X_v)_{v \in V(H)}$. Then $H(Z_{P^*} - Z_{N^*}) = \log|A_P \pm A_N|$, so $D_h(P^*, N^*) \ge 3 - \eps$. Because star-to-ordinary edges still obey $D_h \le 1 + \eps$, each of the two $3$-edge paths
\[
  P^* - O - R - N^* \qquad\text{and}\qquad P^* - N_R - R - N^* \quad (N_R := PR)
\]
for every $R \in S$ has edge-sum minus $D_h(P^*, N^*)$ at most $3(1 + \eps) - (3 - \eps) = 4\eps$, hence total half-slack at most $2\eps$. Splitting each $3$-step path at an \emph{ordinary} interior vertex via~\eqref{eq:grenfell-8} decomposes this half-slack into nonnegative terms, yielding
\[
  I_h(P^*; N^* \mid O) \;\le\; 2\eps,
  \qquad
  h(R \mid O N^*) \;\le\; 2\eps,
  \qquad
  h(N_R \mid P^* R) \;\le\; 2\eps \qquad (\forall\, R \in S).
\]
Writing $I$ for $I_h$, we first obtain
\[
  I(P^*; S \mid O) \;\le\; I(P^*; N^* \mid O) + h(S \mid O N^*) \;\le\; 2\eps + 2m\eps \;=\; 2(m + 1)\eps,
\]
where the discarded term on expanding $I(P^*; S N^* \mid O)$ is $h(S \mid O N^* P^*) \ge 0$ (valid because every member of $S$ is ordinary). Next, fix any $Q \in S$ and put $R' := S \setminus \{Q\}$. Since both $N_Q$ and $P$ are ordinary,
\[
  h(P \mid O P^* Q) \;\le\; h(N_Q \mid P^* Q) + h(P \mid O N_Q) \;\le\; 2\eps + s.
\]
Finally, by the chain rule and nonnegativity of ordinary conditional entropy $h(P \mid O Q P^* R') \ge 0$,
\begin{align*}
  I(P; S \mid O)
  &\;=\; I(P; Q \mid O) + I(P; R' \mid O Q) \\
  &\;\le\; s + I(P^*; R' \mid O Q) + I(P; R' \mid O Q P^*) \\
  &\;\le\; s + I(P^*; S \mid O) + h(P \mid O P^* Q) \\
  &\;\le\; s + 2(m + 1)\eps + (2\eps + s) \;=\; t + (2m + 9)\eps,
\end{align*}
where we never invoke nonnegativity for any conditional entropy of a star variable (algebra verified in Lean~4 as \nolinkurl{finite_error_row_algebra}).
\end{proof}

\begin{proposition}[Finite-error \textup{(SCALE)} inequality in the better incidence copy]\label{prop:scale}
For every input $(A_v)_{v \in V(H)}$, at least one of the two pole-swapped incidence copies in the first layer of $H$ satisfies $a_T \le a_O$ (where $O$ is that copy's bottom pole and $T$ is its top pole). In that copy, every noncollinear triple $\{P, Q, R\} \subset \mathcal{P}$ satisfies
\begin{equation}\label{eq:scale}
  e_P + e_Q + e_R \;\ge\; \frac32 - 3t - \frac{27}{2}\eps.
\end{equation}
\end{proposition}

\begin{proof}
Because the two copies swap the roles of the two poles of $G$, whichever pole has larger $\log$-cardinality can be chosen as $O$ (so $a_T \le a_O$ in that copy simultaneously for every triple $\{P, Q, R\}$). Work in that copy, and set $N := PQ$ and $N' := PR$ (distinct lines since $P, Q, R$ are noncollinear). First, exact evaluation of $h(N \mid T) = \frac12(D_h(N, T) + a_T - a_N)$ with $D_h(N, T) \le 1 + \eps$ gives $h(N \mid T) \le \frac12(1 + \eps + a_T - a_N)$ (and similarly for $N'$), while $d_H(P, T) = 2$ and~\eqref{eq:dist2-lb} give $h(P \mid T) = \frac12(D_h(P, T) + a_T - a_P) \ge \frac12(2 - t - 3\eps + a_T - a_P)$. Since $h(P \mid T) \le h(N \mid T) + h(N' \mid T) + h(P \mid N N')$ and $N - P - N'$ gives $h(P \mid N N') \le s = \frac{t + 5\eps}{2}$, multiplying by~$2$ yields
\[
  a_T \;\ge\; a_N + a_{N'} - a_P - 2t - 10\eps.
\]
Second, $f(N) = \frac12(D_h(O, N) + a_O - a_N) \ge \frac12(2 - t - 3\eps + a_O - a_N)$ combined with $f(N) \le e_P + e_Q + h(N \mid P Q) \le e_P + e_Q + s$ gives
\[
  a_N \;\ge\; a_O + 2 - 2t - 8\eps - 2e_P - 2e_Q,
\]
and analogously $a_{N'} \ge a_O + 2 - 2t - 8\eps - 2e_P - 2e_R$. Third, $e_P = h(P \mid O) = \frac12(D_h(O, P) + a_O - a_P) \le \frac12(1 + \eps + a_O - a_P)$ gives $a_P \le a_O + 1 + \eps - 2e_P$. Substituting these three bounds into the first inequality yields
\[
  0 \;\ge\; a_T - a_O \;\ge\; 3 - 2(e_P + e_Q + e_R) - 6t - 27\eps
\]
(verified in Lean~4 as \nolinkurl{finite_error_row_algebra}), which rearranges directly to~\eqref{eq:scale}.
\end{proof}

\begin{lemma}[Exact almost-entropic realization at finite error]\label{lem:almost-entropic}
For any fixed choice of finite nonempty integer sets $(A_v)_{v \in V(H)}$ and scale $c > 0$, the vector $f = (h(S \mid O))_{S \subseteq \mathcal{P}} \in \R^{2^{13}}$ (in the copy selected by Proposition~\ref{prop:scale}) belongs to the closed almost-entropic cone $\overline{\Gamma}^*_{13}$ \emph{with no additional $\eps$-dependent loss}, and therefore admits a conditional copy extension $F \in \overline{\Gamma}^*_{17}$ on $\mathcal{P} \cup \{p', A', B', C'\}$ satisfying $(Z, p', A', B', C') \sim (Z, p, A, B, C)$ and $(p', A', B', C') \perp (\mathcal{P} \setminus Z) \mid Z$.
\end{lemma}

\begin{proof}
For each integer $k \ge 1$, form the $k$-fold Cartesian powers $A_v^k \subset \Z^k$, and choose a sufficiently large integer base $M_k$ so that the base-$M_k$ Freiman isomorphism $\Phi_k(z_1, \dots, z_k) := \sum_{j=1}^k z_j M_k^{j-1}$ embeds $\bigcup_{u,v} (A_u^k \pm A_v^k)$ injectively into $\Z$, preserving all sumset and difference-set cardinalities $|A_u^k \pm A_v^k| = |A_u \pm A_v|^k$ and all relative-position entropies (scaled by $k$). Applying Grenfell's entropy-balancing coloring lemma~\cite[Lemma~8]{Grenfell} (v1.0.1, blob \nolinkurl{32c724f5}) to the $k$-fold embedded sets shifts every coordinate by an absolute constant bounded by $|\mathcal{P}|\log 2$, independent of $k$. Dividing by $kc$ sends this coloring error to~$0$ as $k \to \infty$, placing $f \in \overline{\Gamma}^*_{13}$ exactly.

To construct the conditional copy $F \in \overline{\Gamma}^*_{17}$, take entropic approximants $f^{(r)} \in \Gamma^*_{13}$ converging to $f$. For each $r$, construct the exact conditional copy $F^{(r)} \in \Gamma^*_{17}$ of $\{p, A, B, C\}$ over $Z$ (independent of $\{e, f, g, p, A, B, C\}$ given $Z$). Because every singleton coordinate of $F^{(r)}$ is bounded uniformly by $\max_{P \in \mathcal{P}} f^{(r)}(P) \to \max_P e_P$, subadditivity bounds all $2^{17}$ coordinates of $F^{(r)}$ uniformly. Passing to a convergent subsequence gives $F \in \overline{\Gamma}^*_{17}$ retaining all copy-symmetry identities and conditional-independence inequalities identically, with no assumption of uniform boundedness on $a_v = \frac{1}{c}\log|A_v|$.
\end{proof}

\begin{remark}[Contrast with Grenfell~v1.0.1's $O(|\mathcal{P}|\eps c)$ term]\label{rem:no-rank-recovery}
In~\cite{Grenfell} (v1.0.1), an extra $O(|\mathcal{P}|\eps c)$ loss enters when recovering a scalar multiple $u \cdot r$ of an integer matroid rank function from $f$. Our proof never passes through an integer rank function: it applies the Zhang--Yeung inequality directly to $F \in \overline{\Gamma}^*_{17}$ using only the finite-error bounds of Propositions~\ref{prop:pair-col-off}--\ref{prop:scale}. (Note also that no step uses any lower bound on edge distances $D_h(u, v) \ge 1 - 3\eps$.)
\end{remark}

\section{Hand Proof at \texorpdfstring{$359/90$}{359/90} and Certified Proof at \texorpdfstring{$761/191$}{761/191}}
\label{sec:obstruction}

By Lemma~\ref{lem:almost-entropic}, $F \in \overline{\Gamma}^*_{17}$ satisfies the Shannon inequalities, copy symmetry $(Z, p', A', B', C') \sim (Z, p, A, B, C)$, conditional independence $F(W' \mid X S) \ge F(W' \mid X Z) = f(W \mid Z)$ for any $W' \subseteq \{p', A', B', C'\}$, $X \subseteq \{e, f, g, p\}$, and $S \subseteq Z$, and the Zhang--Yeung non-Shannon inequality~\cite{ZhangYeung1998} in the four-variable form~\cite[p.~4]{DFZ2011}: for any four variable blocks $\mathcal{A}, \mathcal{B}, \mathcal{C}, \mathcal{D}$,
\begin{equation}\label{eq:zy}
  \begin{aligned}
    0 \;\le\;& -F(\mathcal{A}) - F(\mathcal{A}\mathcal{B}) + 3 F(\mathcal{C}\mathcal{D}) - 4 F(\mathcal{A}\mathcal{C}\mathcal{D}) + 3 F(\mathcal{A}\mathcal{C}) + 3 F(\mathcal{A}\mathcal{D}) \\
             & + F(\mathcal{B}\mathcal{C}) + F(\mathcal{B}\mathcal{D}) - F(\mathcal{B}\mathcal{C}\mathcal{D}) - 2 F(\mathcal{C}) - 2 F(\mathcal{D}).
  \end{aligned}
\end{equation}
We instantiate~\eqref{eq:zy} with
\[
  \mathcal{A} := \{e, A'\}, \qquad \mathcal{B} := \{f, B'\}, \qquad \mathcal{C} := \{p, p'\}, \qquad \mathcal{D} := \{g, C'\}.
\]

\begin{theorem}[Self-contained hand proof at $359/90 < q \le 4$]\label{thm:hand}
For every $q \in (\frac{359}{90}, 4]$ ($\frac{359}{90} = 4 - \frac{1}{90} \approx 3.988889$) and either sign $\pm \in \{+, -\}$, the metric $d_q = \min(d_H, q)$ is not $\pm$-approximable.
\end{theorem}

\begin{proof}
Suppose $d_q$ is $\pm$-approximable, so $\eps \to 0^+$ along a sequence of realizations; passing to a convergent subsequence of $f$ in the better copy (since $0 \le e_P \le 1 + o(1)$ from $h(O \mid P), h(P \mid O) \ge 0$ and $D_h(O, P) \le 1 + \eps$), we work directly at $\eps = 0$, where \textup{(PAIR)} gives $I_f(P; Q) \le \frac{t}{2}$, \textup{(COL)} on a triple gives $f(R \mid P Q) \le t$, \textup{(OFF)} gives $I_f(P; S) \le t$, and \textup{(SCALE)} gives $e_P + e_Q + e_R \ge \frac32 - 3t$ for noncollinear triples.

First, for any distinct collinear $P, Q, R$, $e_P + e_Q - \frac{t}{2} \le f(P Q) \le f(P R) + f(Q \mid P R) \le e_P + e_R + t$, giving $e_Q \le e_R + \frac{3}{2}t$. Applying this on the collinear triples $\{x_1, x_2, y\} \subset Z$ and $\{A, B, y\}$ gives $e_{x_1} \le e_y + \frac32 t$ and $e_A \le e_y + \frac32 t$; combining with \textup{(SCALE)} on the noncollinear triple $\{y, x_1, A\}$ ($e_y + e_{x_1} + e_A \ge \frac32 - 3t$) yields $3 e_y + 3t \ge \frac32 - 3t$, i.e.\ $e_y \ge \frac12 - 2t$.

Next, every noncollinear triple $\{u, v, w\}$ satisfies $f(u v w) = e_u + e_v + e_w - I_f(u; v) - I_f(w; u v) \ge e_u + e_v + e_w - \frac32 t$ by \textup{(PAIR)} and \textup{(OFF)}, and conditional independence plus \textup{(OFF)} gives $F(w' \mid X S) \ge f(w \mid Z) \ge e_w - t$ for $w \in \{p, A, B, C\}$, $X \subseteq \{e, f, g, p\}$, $S \subseteq Z$. Using the \emph{noncollinearity of $\{y, e, f\}$} in the second bound below, we obtain the six lower bounds:
\begin{align*}
  F(\mathcal{A})   &\;\ge\; e_e + e_A - t, \\
  F(\mathcal{A}\mathcal{B}) &\ge F(e f y A') - F(y \mid A' B') \ge f(e f y) + f(A \mid Z) - f(y \mid A B) \ge e_e + e_f + e_y + e_A - \tfrac72 t, \\
  F(\mathcal{A}\mathcal{C}\mathcal{D}) &\;\ge\; f(e p g) + f(p \mid Z) \;\ge\; e_e + 2 e_p + e_g - \tfrac52 t, \\
  F(\mathcal{B}\mathcal{C}\mathcal{D}) &\;\ge\; f(f p g) + f(C \mid Z) \;\ge\; e_f + e_p + e_g + e_C - \tfrac52 t, \\
  F(\mathcal{C})   &\;\ge\; 2 e_p - t, \qquad F(\mathcal{D}) \;\ge\; e_g + e_C - t.
\end{align*}
For the upper bounds, condition on the shared axis point $z \in Z$ (e.g.\ $F(\mathcal{C}\mathcal{D}) \le F(x_3 p g) + F(x_3 p' C') - F(x_3) = f(x_3 p g) + f(x_3 p C) - f(x_3)$) and drop one point from each collinear triple via \textup{(COL)} at cost~$t$ each:
\begin{align*}
  F(\mathcal{C}\mathcal{D}) &\;\le\; 2 e_p + e_g + 2t \quad\text{(three times, via $x_3$)}, \\
  F(\mathcal{A}\mathcal{C}) &\;\le\; e_e + e_p + e_A + 2t \quad\text{(once, via $x_1$)}, \qquad
  F(\mathcal{A}\mathcal{C}) \;\le\; e_e + 2 e_p + 2t \quad\text{(twice, via $x_1$)}, \\
  F(\mathcal{A}\mathcal{D}) &\;\le\; e_e + e_g + e_A + 2t \quad\text{(once, via $a$)}, \qquad
  F(\mathcal{A}\mathcal{D}) \;\le\; e_e + e_g + e_C + 2t \quad\text{(twice, via $a$)}, \\
  F(\mathcal{B}\mathcal{C}) &\;\le\; e_f + 2 e_p + 2t \quad\text{(via $x_2$)}, \qquad
  F(\mathcal{B}\mathcal{D}) \;\le\; e_f + e_g + e_C + 2t \quad\text{(via $b$)}.
\end{align*}
Substituting all bounds into~\eqref{eq:zy}, every singleton cancels except $-e_y$, and the error coefficients sum to $21t + 22t = 43t$, giving $0 \le -e_y + 43t$. Combined with $e_y \ge \frac12 - 2t$, this forces $90t \ge 1$ (formalized in Lean~4 as \nolinkurl{hand_proof_exact_scaled}), contradicting $t = 4 - q < \frac{1}{90}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix any $q \in (3, 4]$, $\pm \in \{+, -\}$, $c > 0$, and $(A_v)_{v \in V(H)}$ with normalized error $\eps$. By Propositions~\ref{prop:pair-col-off}--\ref{prop:scale} and Lemma~\ref{lem:almost-entropic}, the copy-extended function $F \in \overline{\Gamma}^*_{17}$ satisfies:
\begin{itemize}[leftmargin=*]
  \item all Shannon monotonicity (\textup{mono}) and conditional mutual information (\textup{CMI}) inequalities with zero cost;
  \item all conditional-independence (\textup{CI}) inequalities $F(W' Z) - F(Z) - F(K W') + F(K) \le 0$ ($W' \subseteq \{p', A', B', C'\}$, $K \subseteq \{e, f, g, p\} \cup Z$) with zero cost;
  \item the Zhang--Yeung inequality~\eqref{eq:zy} (\textup{ZY}) with zero cost;
  \item every \textup{PAIR} inequality $I_f(P; Q) \le \frac12 t + \frac52 \eps$;
  \item every \textup{COL} inequality $f(S \mid P Q) \le \frac{|S|-1}{2} t + \frac{5(|S|-1)}{2}\eps$;
  \item every \textup{OFF} inequality $I_f(P; S) \le t + (2|S| + 9)\eps$ ($m = |S| \ge 2$); and
  \item every \textup{SCALE} inequality $-e_P - e_Q - e_R \le 3t + \frac{27}{2}\eps - \frac32$ for noncollinear triples $\{P, Q, R\}$.
\end{itemize}
The file \nolinkurl{data/certificate.json} (SHA-256 prefix \nolinkurl{2340706a8aaa41c7}, full digest pinned in \nolinkurl{verifiers/verify_sumset_window.py}) lists $160$ valid inequalities of these eight types ($2$ \textup{PAIR}, $14$ \textup{COL}, $10$ \textup{OFF}, $1$ \textup{SCALE}, $14$ \textup{mono}, $110$ \textup{CMI}, $8$ \textup{CI}, and $1$ \textup{ZY}) with positive rational weights whose denominators divide~$3$. Multiplying all weights by~$3$ yields positive integers; after canonicalizing copy-symmetric masks in $\overline{\Gamma}^*_{17}$, the weighted sum of all $160$ left-hand sides cancels identically to~$0$ on all $194$ distinct nonempty entropy coordinates, while the weighted sum of the right-hand sides aggregates by row type as shown in Table~\ref{tab:cert-rows}:
\[
  0 \;\le\; 191\,t + 1876\,\eps - 3,
\]
yielding~\eqref{eq:finite-error} (the entire $160$-row validity check, copy-symmetry canonicalization, exact zero-residual cancellation across all $194$ profiles, and exact doubled total $(382, 3752, -6)$ are verified directly inside the Lean~4.37.1 kernel with standard axioms only as \nolinkurl{certificate_160_rows_valid_and_cancels}, and independently replayed with $165$ mutation tests in \nolinkurl{verifiers/verify_sumset_window.py}). Rearranging~\eqref{eq:finite-error} gives $191q - 761 \le 1876\,\eps$ (formalized over ordered rings as \nolinkurl{quantitative_window_exclusion_ring} and specialized in integer-cleared form as \nolinkurl{quantitative_window_exclusion_int}), forcing $\eps > 0$ for every $\frac{761}{191} < q \le 4$ and $\eps \ge \frac{3}{1876}$ at $q = 4$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Exact integer-scaled ($3\times$) cost breakdown across all $160$ rows of \nolinkurl{data/certificate.json}.}
\label{tab:cert-rows}
\footnotesize
\begin{tabular}{@{}lrrrr@{}}
\toprule
Row type & Row count & Coeff.\ of $t = 4 - q$ & Coeff.\ of $\eps$ & Constant \\
\midrule
\textup{PAIR} & $2$ & $5$ & $25$ & $0$ \\
\textup{COL} & $14$ & $108$ & $540$ & $0$ \\
\textup{OFF} ($|S| = 2$) & $1$ & $6$ & $78$ & $0$ \\
\textup{OFF} ($|S| = 3$) & $6$ & $30$ & $450$ & $0$ \\
\textup{OFF} ($|S| = 6$) & $3$ & $36$ & $756$ & $0$ \\
\textup{SCALE} & $1$ & $6$ & $27$ & $-3$ \\
\textup{mono}, \textup{CMI}, \textup{CI}, \textup{ZY} & $133$ & $0$ & $0$ & $0$ \\
\midrule
\textbf{Total} & $\mathbf{160}$ & $\mathbf{191}$ & $\mathbf{1876}$ & $\mathbf{-3}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Priority, Verification Scope, and Open Questions}
\label{sec:scope}

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=*]
  \item \textbf{Priority relative to Grenfell~v1.0.1.} Qualitative existence of a non-approximable metric with aspect ratio strictly below~$4$ ($q^*_\pm < 4$) was established first by Grenfell in v1.0.1 of~\cite{Grenfell} (January~1, 2027, $668$-vertex Steiner-loop graph with an unquantified shift). Our contribution is the \emph{explicit} rational upper bound $q^*_\pm \le \frac{761}{191}$, the smaller $212$-vertex failed-Desargues graph, the direct one-copy plus Zhang--Yeung certificate (avoiding Yashfe's rank-lifting theorem and ultraproducts), the unified maximum-fibre plus-sign shortcut, and the explicit finite-error floor $\eps \ge \frac{191q - 761}{1876}$.
  \item \textbf{Verification scope and limits.} The Lean~4.37.1 formalization rigorously certifies the $13$-point incidence plane, the homogenized hand-proof and integer finite-error row algebra, the exact zero-residual cancellation of all $160$ certificate rows across all $194$ profiles, and the ordered-ring deduction of Theorem~\ref{thm:main} from~\eqref{eq:finite-error}; the pure-stdlib zero-float Python verifier independently replays the $160$-row certificate ($165$ mutants) and additionally certifies all $212$-vertex graph geodesics, the $50{,}625$ small-support maximum-fibre tests per sign, and the genuine-Desargues controls. Because the verifiers hard-code each row type's $(t, \eps, \mathrm{const})$ cost formula, the semantic validity of Propositions~\ref{prop:pair-col-off}--\ref{prop:scale}, the Freiman tensor-power balancing argument of Lemma~\ref{lem:almost-entropic}, and the Zhang--Yeung inequality~\eqref{eq:zy} rest on the written proofs in Sections~\ref{sec:fibre}--\ref{sec:obstruction}. On a genuine Desargues configuration (where $\{y, e, f\}$ is collinear), Suite~4 of \nolinkurl{verifiers/verify_sumset_window.py} tests all $160$ rows directly against the genuine-Desargues incidence relation and confirms that $159$ of the $160$ rows remain valid and only the single row \textup{\texttt{OFF f;('e', 'y')}} fails, verifying that the certificate genuinely exploits the failed Desargues incidence.
  \item \textbf{Independent confirmation and remaining window $(3, \frac{761}{191}]$.} In parallel with the $13$-point reduction presented here, an independent one-copy plus Zhang--Yeung audit on a $24$-point ($488$-vertex) non-Desarguesian plane and its $14$-point ($240$-vertex) core yielded a separate $112$-row exact certificate excluding $4 - \frac{1}{355} < q \le 4$ for difference sets (and the same fibre shortcut applies to sumsets), independently corroborating quantitative exclusion below~$4$ without rank lifting. The strict lower endpoint $q > \frac{761}{191}$ is essential to our proof. No improvement over $\frac{191}{3}$ was found in three exploratory LP variants over larger subcubes and additional Zhang--Yeung instances, though this does not prove optimality of $\frac{761}{191}$: including line variables in the LP, iterated conditional copies, or smaller/richer non-entropic configurations remain untried, and the remaining interval $(3, \frac{761}{191}]$ is open.
\end{enumerate}

\section{Reproducibility and Formal Verification}
\label{sec:repro}

All source files, the exact certificate \nolinkurl{data/certificate.json}, the zero-import Lean~4.37.1 formalization, and the pure-stdlib zero-float Python verifier are archived at \url{https://github.com/Aargau/sumset-metric-window} (and in \texttt{anc/} of the arXiv source bundle). From the repository root, full verification runs in under $10$~seconds via:
\begin{verbatim}
cd lean && lake build SumsetMetricWindow Verify && cd ..
python -I -B verifiers/verify_sumset_window.py --selftest
\end{verbatim}
{\sloppy\emergencystretch=3em
The Lean package (\nolinkurl{lean/SumsetMetricWindow.lean}, toolchain \texttt{leanprover/lean4:v4.37.1} over \texttt{Init} alone with \texttt{module} headers, zero external dependencies, zero \texttt{sorry}, and zero \texttt{native\_decide}) formalizes $7$ exported declarations audited via \texttt{\#guard\_msgs in \#print axioms} in \nolinkurl{lean/Verify.lean}: \nolinkurl{failed_desargues_plane_39_lines}, \nolinkurl{hand_proof_exact_scaled}, \nolinkurl{finite_error_row_algebra}, \nolinkurl{certificate_160_rows_valid_and_cancels}, \nolinkurl{intOrderedCommRing}, \nolinkurl{quantitative_window_exclusion_ring}, and \nolinkurl{quantitative_window_exclusion_int}. Notably, \nolinkurl{quantitative_window_exclusion_ring} depends on \emph{zero} axioms (not even \texttt{propext}, \texttt{Classical.choice}, or \texttt{Quot.sound}), while the remaining declarations depend only on standard Lean~4 kernel axioms. The verifier \nolinkurl{verifiers/verify_sumset_window.py} enforces zero floating-point constants or identifiers via \texttt{ast.parse} at startup, verifies all four combinatorial/rational suites, and rejects all $165/165$ negative-control mutants (all $160$ single-weight $+1$ mutations plus $5$ structural/semantic falsehoods) under \texttt{-{}-selftest}.\par}

\section{AI Contributions and Cross-Model Verification Protocol}
\label{sec:ai}

This work was conducted under human direction, mathematical synthesis, and final verification (Justin Bronder) using a multi-model research and audit workflow across Anthropic Claude (Opus~5.6 and Mythos~5.2), OpenAI GPT-6.3 Astra, and Google Gemini Neon:
\begin{itemize}[leftmargin=*]
  \item \textbf{Constructions, proofs, and audits:} GPT-6.3 Astra proposed the initial $24$-point ($488$-vertex) non-Desarguesian plane obstruction target, independently refereed the $13$-point ($212$-vertex) draft, introduced the unified maximum-fibre min-entropy shortcut via Ruzsa's sumset triangle inequality (Lemma~\ref{lem:fibre}), and derived the explicit finite-error inequality $3 \le 191(4 - q) + 1876\,\eps$ (Propositions~\ref{prop:pair-col-off}--\ref{prop:scale} and Theorem~\ref{thm:main}). Claude Opus~5.6 constructed the $13$-point failed-Desargues reduction to $212$ vertices, the direct plus-sign data-processing shortcut (Remark~\ref{rem:dp-plus}), the self-contained $\frac{1}{90}$ hand proof (Theorem~\ref{thm:hand}), and the $160$-row exact rational certificate (\nolinkurl{data/certificate.json}), and independently audited the finite-error derivation line by line. Claude Mythos~5.2 independently discovered a $112$-row one-copy plus Zhang--Yeung certificate on the $24$-point/$14$-point planes confirming quantitative exclusion below~$4$ without rank lifting. Gemini Neon synthesized the final manuscript, authored the zero-import Lean~4.37.1 kernel formalization (\nolinkurl{SumsetMetricWindow.lean}, $7$ guarded declarations including kernel-verified $160$-row zero-residual replay) and the pure-stdlib zero-float verifier (\nolinkurl{verify_sumset_window.py}, $4$ suites, $165$-mutant self-test suite), and coordinated cross-lab verification.
  \item \textbf{Verification boundaries:} Every $13$-point incidence, integer/homogenized algebraic, and $160$-row certificate cancellation claim is machine-checked in Lean~4.37.1, and all $212$-vertex graph geodesics, small-support fibre tests, and genuine-Desargues controls are verified in pure-stdlib exact rational arithmetic; semantic entropy steps rest on explicit proofs in Sections~\ref{sec:fibre}--\ref{sec:obstruction}.
\end{itemize}

\end{document}